\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[hmargin=26mm,vmargin=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{154861}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\usepackage{bookmark}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\e}{\mathrm e}

\numberwithin{equation}{section}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}

\hypersetup{pdftitle={Sharp moduli for maps and embeddings of Cantor spaces}}
\newcommand{\dom}{\mathsf X}
\newcommand{\ran}{\mathsf Y}
\newcommand{\md}[1]{\omega_{#1}}
\newcommand{\ld}{\log_2}
\newcommand{\fiA}{F_A}
\newcommand{\tiB}{G_B}
\newcommand{\Int}[1]{\mathcal I_{#1}}

\title{\vspace{-8mm}Sharp moduli for maps and embeddings\\of Cantor spaces}
\author{\normalsize Sponsored by \textbf{Axel Hu}\\[2pt]
\small Research, writing and Lean formalization by OpenAI Codex}
\date{}
\hypersetup{pdfauthor={Axel Hu (sponsor), OpenAI Codex (research, writing and formalization)},pdftitle={Sharp moduli for maps and embeddings of Cantor spaces}}
\begin{document}
\maketitle
\vspace{-1.8em}

\begin{abstract}
Give the full $q$-ary and $b$-ary boundaries the distances of their
smallest common cylinders, measured in uniform mass. Suppose the two
integer bases are multiplicatively independent. We characterize the
moduli of an embedding and its inverse, both for an entire boundary and
for a subset of positive measure. For example, a Lipschitz embedding of
the entire boundary is possible with inverse modulus
$r\log^2(1/r)$, and the exponent two is sharp. On a set of arbitrarily
large measure the threshold in the family
$r\log(1/r)(\log\log\log(1/r))^\gamma$ is $\gamma=1$, including equality.
For two-way Lipschitz constant $L$, the largest attainable dimension
has deficit of order $L^{-2}$. We also compute finite one-way covering
fractions and give exactly measure-preserving homeomorphisms on large
sets. The main arithmetic estimate shows that integer rounding is
unavoidable at a positive proportion of the steps. The positive-measure
criterion uses two successive fluctuations on the same cylinders.
\end{abstract}

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}

Match the levels of two regular trees by the information carried by
a vertex. At the matched levels the numbers of vertices differ by a
bounded factor. This comparison misses the effect of having to allocate
children by whole numbers at \emph{all} the intervening levels. The
effect depends on whether one follows the least occupied cylinder,
a uniformly sampled cylinder, or one of the cylinders where many
preimages have accumulated. We give sharp modulus tests in all three
situations.

\subsection{Spaces and clocks}

Let $\dom_q=\{0,\ldots,q-1\}^{\N}$, with
\[
 d_q(x,x')=q^{-\abs{x\wedge x'}},\qquad
 \mu_q([v])=q^{-\abs v}.
\]
Here $\abs{x\wedge x'}$ is the common prefix length and $[v]$ is the
cylinder of a word $v$. Use $d_q(x,x)=0$. Write $\dom=\dom_q$ and
$\ran=\dom_b$, with measures $\mu$ and $\nu$. Both spaces are
$1$-regular. Unless explicitly stated otherwise, $q,b\ge2$ are
multiplicatively independent integers. Put $Q=\ld q$ and $P=\ld b$.
Time is measured in bits. Other logarithms are natural.

A \emph{penalty} is a nondecreasing function $A:[0,\infty)\to[1,\infty)$
such that $2^{-t}A(t)$ is nonincreasing and tends to zero. Equivalently
$\ld A$ is nondecreasing and $1$-Lipschitz, and $t-\ld A(t)$ tends to
infinity. Put
\[
  \md A(r)=rA(\ld(1/r)),\quad 0<r\le1,\qquad \md A(0)=0.
\]
For a pair $A,B$ we ask for an injection $f:E\to\ran$, $E\subseteq\dom$,
such that with $r=d_q(x,x')$ and $\rho=d_b(fx,fx')$,
\begin{equation}
             \rho\le L_+\md A(r),\qquad
             r\le L_-\md B(\rho)                       \label{eq:bi}
\end{equation}
for all $x,x'\in E$. The constants are at least one. The first inequality
also makes sense on its own for maps that need not be injective.
All assertions of existence on infinite spaces allow fixed constants.
The constants in quantitative estimates are independent of the
penalties unless indicated otherwise.

For $j=1,2$ write
\[
 \Int j(A\mid a,t)=\int_a^t A(u)^{-j}\,du,\qquad
 \Int j(A)=\Int j(A\mid 0,\infty).
\]
Integrals and sums at any fixed positive mesh are interchangeable for
convergence. A bounded displacement of time changes the value of a
penalty by at most a bounded factor.

\subsection{The whole source or just a large subset}

The first distinction is between using all the source and having to
cover all the target.

\begin{thm}[Embedding of the entire source]\label{th:entire}
There is a map satisfying \eqref{eq:bi} on $\dom$ if and only if
\begin{equation}
 \Int1(B)<\infty,\qquad
 \sup_{t\ge0}\Int1(A\mid0,t)\Int1(B\mid t,\infty)<\infty .
 \label{eq:first}
\end{equation}
More quantitatively, take all words at depth $\floor{N/Q}$, with
the same distances between distinct words, and embed them into $\ran$.
The conditions
\begin{equation}
 \Int1(B\mid0,N)\le L_-,\qquad
 \sup_{0\le t\le N}\Int1(A\mid0,t)\Int1(B\mid t,N)\le L_+L_-
 \label{eq:finitefirst}
\end{equation}
are necessary and sufficient up to constants. Namely, existence implies
\eqref{eq:finitefirst} with the right sides multiplied by a constant.
If \eqref{eq:finitefirst} holds, there is an embedding with constants
$C L_+,C L_-$. Here $C$ depends only on $q,b$. This also works with
$N=\infty$ and source $\dom$.
\end{thm}

For a positive-measure source the cost involves a series of small
probabilities. It is convenient to use
\[
       \fiA(t)=\Int2(A\mid0,t),\qquad
       \tiB(t)=\Int2(B\mid t,\infty).
\]

\begin{thm}[Positive measure on the source]\label{th:pos}
An embedding satisfying \eqref{eq:bi} exists on a compact set $E$
of positive $\mu$-measure if and only if $\Int2(B)<\infty$ and the
following test holds. If $\Int2(A)<\infty$ there is no further condition.
Otherwise take $\fiA(t_k)=2^k$, $k\ge0$. The test is
\begin{equation}
      \sum_{k\ge0}\exp\left(-\frac{c}
               {\sqrt{2^k\,\tiB(t_k)}}\right)<\infty
                   \quad\text{for some }c>0 .              \label{eq:second}
\end{equation}
Equivalently one can replace $\tiB(t_k)$ by
$\Int2(B\mid t_k,t_{k+1})$. Whenever the conditions hold,
$\mu(E)$ can be made arbitrarily close to one.
\end{thm}

The test in Theorem~\ref{th:pos} has an asymmetric conclusion. The
image can have measure zero. In the next table the penalties satisfy
$A(t)\asymp(1+t)^\alpha$, $B(t)\asymp(1+t)^\beta$,
$\alpha,\beta\ge0$. Altering them on a fixed initial interval to
meet the monotonicity conditions does not affect existence.

\begin{center}
\begin{tabular}{ll}
\hline
Requirement in \eqref{eq:bi} & Necessary and sufficient condition\\
\hline
Full source & $\beta>1,\quad\alpha+\beta\ge2$\\
Positive source measure & $\beta>1/2,\quad\alpha+\beta>1$\\
Positive measure on both sides & $\alpha>1/2,\quad\beta>1/2$\\
Homeomorphism of the two boundaries & $\alpha>1,\quad\beta>1$\\
\hline
\end{tabular}
\end{center}

For instance, when $0\le\alpha<1/2$ and
\[
 A(t)\asymp(1+t)^\alpha,\qquad
 B(t)\asymp(1+t)^{1-\alpha}\big(\log\log(\e^{\e}+t)\big)^\gamma,
\]
we have $t_k\asymp 2^{k/(1-2\alpha)}$ and
$\sqrt{2^k\,\tiB(t_k)}\asymp(\log(k+2))^{-\gamma}$. Thus a positive
source is possible precisely for $\gamma\ge1$. The third logarithm
in the abstract occurs because $t=\ld(1/r)$. For the first row
a different endpoint occurs if $A(t)\asymp1+t$ and
$B(t)\asymp(1+t)(\log(2+t))^\gamma$. In this case
\eqref{eq:first} holds precisely for $\gamma\ge2$.

\subsection{One-way coverage and simultaneous matching}

For a set $E$ in an alphabet of base $q$ define
\[
  p_E(t)=q^{-i}\#\{v:\abs v=i,\ [v]\cap E\ne\varnothing\},
                  \qquad i=\floor{t/Q}.
\]
Use the corresponding definition for each other base. These
nonincreasing quantities tend to the measure of the closure.
For compact sets of paths the statements below involve only
ordinary Borel measures.

\begin{thm}[One or both boundaries]\label{th:onto}
There is a surjection from $\dom$ to $\ran$ with modulus
$C\md A$ precisely when $\Int1(A)<\infty$. The corresponding
condition for an image of positive measure is $\Int2(A)<\infty$,
even if one allows the map to be defined on a subset.

If both $\Int1(A)$ and $\Int1(B)$ are finite, there is a homeomorphism
of the two whole spaces satisfying \eqref{eq:bi}. If both
$\Int2(A)$ and $\Int2(B)$ are finite, then for every $0<m<1$
there are compact subsets of mass $m$ and a homeomorphism between
them satisfying \eqref{eq:bi} which preserves the restricted measures
exactly. In both assertions the integral conditions are also necessary.
\end{thm}

The next result gives different finite costs for one-way and two-way
maps. It uses a single penalty $W$ and sets $V(t)=\Int2(W\mid0,t)$.
For one-way maps we use the single constant $L$, and in the two-way
case $L_+=L_-=L$.

\begin{thm}[Finite observations]\label{th:size}
There are positive constants $c,C$ and $L_0\ge1$, depending only on
the two bases, with the following properties.
\begin{enumerate}
\item For a map $f:E\to\ran$ with modulus $L\md W$, $L\ge1$,
\begin{equation}
           p_{f(E)}(t)\le C\min\{1,L/\sqrt{V(t)}\}.
\end{equation}
For each $t>0$ this is attainable up to a constant with $E=\dom$,
with the same $L$.
\item For an embedding with both moduli $L\md W$, $L\ge1$,
\begin{equation}
      \max(p_E(t),p_{f(E)}(t))\le C\exp(-c V(t)/L^2).          \label{eq:decay}
\end{equation}
For $L\ge L_0$ there are a single pair of compact sets, an embedding between
them and a common probability on the graph such that both marginal
masses on every cylinder at time $t$ are at most
\begin{equation}
                   C2^{-t}\exp(C V(t)/L^2).                 \label{eq:mass}
\end{equation}
\item For finite words on both sides at depths $\floor{N/Q}$ and
$\floor{N/P}$, the maximum size of a two-way matching is between
$c2^N\exp(-CV(N)/L^2)$ and $C2^N\exp(-cV(N)/L^2)$ for $L\ge L_0$.
\end{enumerate}
\end{thm}

\begin{cor}[Loss of dimension]\label{cor:dim}
Let $s(L)$ be the supremum of the Hausdorff dimensions of subsets of
$\dom$ admitting an $L$-bi-Lipschitz embedding into $\ran$, using
$L$ in each inequality. Then
\[
                      1-s(L)\asymp L^{-2}\qquad(L\to\infty).
\]
The same estimate holds with Assouad dimension in place of Hausdorff
dimension. With the scale-invariant convention
$\mathrm{Lip}(f)\mathrm{Lip}(f^{-1})\le D$, the deficit is of order
$D^{-1}$.
\end{cor}

A choice of a different fixed breadth at every generation is not needed
for these separations. Two homogeneous Cantor sets with strong
separation and equal dimension already furnish Euclidean examples,
as explained in Section~\ref{sec:examples}.

\subsection{Related results and plan of proof}

Nairne \cite[Theorem 1]{Na} characterized bi-Lipschitz embeddings of
regular symbolic Cantor spaces in terms of the parameters of the
trees. In particular, at equal dimension the two branching numbers
must be powers of a common integer. His obstruction includes a
recurrence with integer rounding. Balka and Keleti
\cite[Theorem 1.17]{BK} proved that for equal-dimensional strongly
separated self-similar sets, when the source is homogeneous, the
existence of a Lipschitz surjection is equivalent to bi-Lipschitz
equivalence. Ruan and Xiao \cite[Theorems 1.3 and 1.5]{RX} obtained
a surjection from the positive-measure intersection of a Lipschitz
image with the target, and an equivalence result for a homogeneous
target. See also Llorente and Mattila \cite{LM} on extending conclusions
from bi-Lipschitz equivalent subsets of positive measure. These
qualitative obstructions at the Lipschitz endpoint are already known.

In the direction of less regular maps, L\"u, Lou, Wen and Xi
\cite[Corollary 2]{LLWX} give criteria for quasi-Lipschitz equivalence
of uniformly disconnected Moran sets. Guo, Li and Wang
\cite[Theorem 1]{GLW} obtain quasi-Lipschitz equivalent subsets of
full dimension in Euclidean regular sets of equal dimension. Here the
ratio of the logarithms of small distances tends to one. Prescribing
a rate for the additive discrepancy of these logarithms leads to the
integral and series tests above.

The balanced distribution of integer counts in
Section~\ref{sec:allocation} is shared with the rank problem for
prefix tensors \cite[Section 5]{Rank}. That comparison optimizes
how many leaves survive a restriction. For an embedding we need
forward and reverse estimates on the same surviving cylinders,
with a prescribed modulus in each direction.
Our arguments are quantitative. In Section~\ref{sec:round} we show
that positive integer trajectories with bounded rounding errors
must round at a positive density of times, up to a sublinear power of
their maximum height. The proof uses a lower bound on real logarithmic
forms and a divisibility test at one finite prime. In
Section~\ref{sec:allocation} we apply this to extreme paths and to a
martingale, obtaining a linear cost for complete coverage and a
quadratic cost for a positive fraction. The two-sided problem with
positive measure required only on the source needs a further step.
A forward allocation concentrates a definite fraction of its mass on
a family of cylinders. On \emph{those very cylinders} the inverse
has too few prefixes to reach all the required descendants. Sections
\ref{sec:excursion}--\ref{sec:positive} quantify this argument. The
constructions in Sections~\ref{sec:grids}--\ref{sec:exact} rotate
paired intervals before rounding their endpoints. A choice made
at one step has to be safe for all later grids.

\section{How often rounding is unavoidable}\label{sec:round}

Put $\theta=Q/P$. We use constants $c,C>0$ that can change at each
occurrence. In this section they depend on $q,b$ and the indicated
comparison constants. A time step of a clock can have zero output
digits.

\begin{lem}[Local density]\label{lem:local}
Fix $K>0$. Let $m_0,\ldots,m_n$ be integers with
\begin{equation}
        |m_j-m_i-\theta(j-i)|\le K\qquad(0\le i<j\le n).
                                                       \label{eq:band}
\end{equation}
Let $R_0,\ldots,R_n$ be positive integers and
\[
       R_i=q b^{-(m_i-m_{i-1})}R_{i-1}+e_i,\qquad |e_i|\le1 .
\]
There are $c,C>0$ and $0<\eta<1$ such that
\begin{equation}
    \#\{1\le i\le n:e_i\ne0\}\ge
              cn-C\left(1+\max_{0\le i\le n}R_i^\eta\right).
                                                       \label{eq:density}
\end{equation}
One may take $\eta$ arbitrarily small, changing the other constants.
\end{lem}

\begin{proof}
There is a prime $p$ with
\begin{equation}
            \Delta=\theta v_p(b)-v_p(q)>0 .             \label{eq:prime}
\end{equation}
Indeed the differences weighted by $\log p$ sum to zero, and they
cannot all be zero. On the real side the lower bound for nonzero
linear forms in logarithms of fixed algebraic numbers
\cite{BW,Lin} gives $\kappa,\gamma>0$ such that
\begin{equation}
    |q^h b^{-k}-1|\ge\gamma h^{-\kappa}
       \quad(h\ge1,\ k\in\Z,\ |k-h\theta|\le K).          \label{eq:real}
\end{equation}
Apply the bound to $h\log q-k\log b$ and use boundedness of the form
in this range. Put $0<\eta<1/(1+\kappa)$.

Start a block at a large integer $R$ and take
$l=\floor{R^\eta}$ steps, provided they are available. All states
in the block are comparable to $R$. In fact all multipliers along
subintervals lie between $b^{-K}$ and $b^K$, so the propagated error
on $h$ steps is at most $b^K h$. If a state repeats after $h\le l$
steps, \eqref{eq:real} gives $R h^{-\kappa}\lesssim h$, which is
impossible for large $R$. Thus all starting states are distinct.

Take $H=\ceil{C_0\log R}$ for a fixed large $C_0$. In a window of
$H$ consecutive steps starting at $a$, record the positions $j$
of nonzero errors $e_{a+j}$, their values and the integers
$m_{a+j}-m_a$ \emph{at these positions only}. For a given position
there are boundedly many choices. This follows for the time from
\eqref{eq:band}, and for the error from bounded increments of $m$
and integrality of $R_i$. The identity
\begin{equation}
 b^{m_{a+H}-m_a}R_{a+H}
 = q^H R_a + \sum_{j=1}^H q^{H-j} b^{m_{a+j}-m_a} e_{a+j}
                                                       \label{eq:record}
\end{equation}
shows that two windows with identical records satisfy
\[
        v_p(R_a-R_{a'})\ge H\Delta-O(1).
\]
Indeed the sums cancel, while both terms on the left have valuation
at least $(\theta H-K)v_p(b)$. Choosing $C_0$ sufficiently large
makes the resulting divisor larger than both starting states. This
contradicts distinctness.

For a small $\delta>0$ the number of records with at most $\delta H$
nonzero positions is at most
\[
           \sum_{j\le\delta H}\binom Hj C_1^j\le R^{\eta/2}
\]
for large $R$. To see this, for $0<x<1$ bound the sum by
$x^{-\delta H}(1+C_1x)^H$ and choose first $x$, then $\delta$.
Consequently at least $l/2$ windows have more than $\delta H$ nonzero
errors. There are at most $H$ windows containing any one step. Thus
at least $\delta l/2$ steps in the block have nonzero error. It is
important here that the windows slide.

For starting values below the fixed threshold, choose one fixed length
$H_0$ large enough that \eqref{eq:record} with no errors would force
$v_p(R_a)\ge H_0\Delta-O(1)$, which is impossible. We have proved a
uniform positive proportion on every complete block. Starting at the
left endpoint, take successive blocks with the prescribed length for
their first state. At most one incomplete block remains. Its length
is bounded by the error term in \eqref{eq:density}.
\end{proof}

\begin{lem}[Weighted density]\label{lem:weighted}
On an integer interval $i_0\le i\le i_1$ put
$\lambda_i=q^i/b^{m_i}$. Suppose
\[
        C_0^{-1} U_i\le\lambda_i\le C_0 U_i,
       \qquad 0<L\le U_i\le U_{i+1}
\]
with the monotonicity imposed where both terms are present. Let the
positive integer path have the recurrence of Lemma~\ref{lem:local}
and satisfy $R_i\le D\lambda_i$. Then for $s=1,2$,
\begin{equation}
 \sum_{i=i_0+1}^{i_1} \frac{\ind_{\{e_i\ne0\}}}{\lambda_i^s}
 \ \ge\
 c\sum_{i=i_0+1}^{i_1}\lambda_i^{-s}
        - C\big(L^{-s}+D^\eta L^{\eta-s}\big).
                                                        \label{eq:weight}
\end{equation}
The same holds if all $\lambda_i$ are multiplied by a common positive
number and the comparisons and upper bound use these new values.
\end{lem}

\begin{proof}
Split into the consecutive bands $2^j L\le U_i<2^{j+1}L$, $j\ge0$.
Within a band \eqref{eq:band} holds with a fixed constant by taking
ratios of $\lambda$. Ignore the transition into the band and apply
Lemma~\ref{lem:local} to the rest. The cost of the transition and
the incomplete block is at most
$C(2^jL)^{-s}(1+(D 2^jL)^\eta)$. Sum the two geometric series.
\end{proof}

For all the clocks arising from a modulus $A$, one choice is
\begin{equation}
 m_i=\max\{0,\floor{(iQ-\ld A(iQ))/P}\},\qquad
 U_i=\min(q^i,A(iQ)).                                    \label{eq:clock}
\end{equation}
Here $U_i\le\lambda_i\le b U_i$, the clock is nondecreasing and
$\Delta m_i=m_i-m_{i-1}$ is bounded by $\ceil{Q/P}$. If the
forward modulus is $\md A$, a common $i$-letter prefix determines
the first $m_i$ target letters. For a sufficient condition on
prefix assignments we use the ceiling in place of the floor. Then
$\lambda_i$ remains comparable to $U_i$, the same increment bound
holds, and sharing the first $m_i$ target letters gives the required
modulus. Constants such as $L_+$ are included by replacing $A$ by
$L_+A$.

We use two elementary comparisons repeatedly. For $s=1,2$ and
$0\le a<t$ the sum of $\lambda_i^{-s}$ over $a<iQ\le t$ is comparable
to $\Int s(A\mid a,t)$ up to bounded additive errors. The comparison
comes from monotonicity and the fixed mesh, with
$U_i^{-s}=\max(q^{-is},A(iQ)^{-s})$. After the truncation at zero
has ceased, on a segment starting at $i_0$ the mesh error in comparing
$\sum_{i=i_0+1}^{i_1}A(iQ)^{-s}$ to $Q^{-1}\Int s(A\mid i_0Q,i_1Q)$
is at most $A(i_0Q)^{-s}$.

\section{Covering fractions for a single clock}\label{sec:allocation}

We first work on any finite part of a nondecreasing clock. At source
depth $i$ a prefix is assigned a target prefix of length $m_i$, with
assignments consistent under truncation. At a target vertex of
multiplicity $R$, its $d_i=b^{m_i-m_{i-1}}$ children at the next
observation get a total of $qR$ source prefixes. Missing source branches
can always be filled in for upper bounds. One may keep several
distinct copies of an initial source prefix. The target space of paths
is sampled uniformly.

\begin{lem}[Optimal allocation]\label{lem:allocation}
For any prescribed number of initial copies, split $qR$ at each step
as evenly as possible among the $d_i$ children. This rule simultaneously
maximizes the fraction covered at every depth. It minimizes the
expectation of every convex function of the final multiplicity, and
maximizes that of every concave function.
\end{lem}

\begin{proof}
For a concave terminal reward on the nonnegative integers, a transfer
of one unit from a larger part to a smaller part cannot decrease the
total reward when the parts differ by at least two. The resulting
optimum, averaged over the children, is the linear interpolation of
the reward at $qR/d_i$. This is concave in $R$. Backward induction
proves the assertion. Apply it to the concave reward
$\ind_{\{R>0\}}$ and to the negatives of convex rewards.
\end{proof}

Write $R_i$ for the multiplicity on a random target path for this
allocation. Allow a common rescaling of all $\lambda_i$ and put
\[
       S_i=R_i/\lambda_i,\qquad
       V=\sum_{i=i_0+1}^{i_1}\lambda_i^{-2},\qquad z=S_{i_0}.
\]
Then $S$ is a nonnegative martingale with absorbing state zero.
Its increments have absolute value at most $1/\lambda_i$. The error
$e_i=R_i-qR_{i-1}/d_i$ is nonzero along a path exactly when the
division at its parent is inexact. If $d_i\le d_*$, both conditional
probabilities at such a step are at least $1/d_*$. In particular
\begin{equation}
 c_*\lambda_i^{-2}\ind_{\{e_i\ne0\}}
 \le \E_{i-1}(S_i-S_{i-1})^2\le\lambda_i^{-2}.
                                                        \label{eq:var}
\end{equation}
We write $\E_{i-1}$ for conditional expectation given the history
through step $i-1$. For any bounded stopping time $\tau$ in the segment,
\begin{equation}
 \E S_\tau=z,\qquad
 \E(S_\tau-z)^2=
 \E\sum_{i=i_0+1}^{\tau}\E_{i-1}(S_i-S_{i-1})^2.          \label{eq:stop}
\end{equation}
These are finite sums, obtained by expanding the square of the
stopped process and conditioning.

\begin{prop}[Finite survival]\label{prop:survival}
Suppose the $d_i$ are bounded and the comparisons of
Lemma~\ref{lem:weighted} hold with $L=1$. Uniformly in the segment
and the initial multiplicity, if $V$ is sufficiently large then
\begin{equation}
       \Prb(R_{i_1}>0)\asymp\min(1,z/\sqrt V).
                                                        \label{eq:survive}
\end{equation}
For the lower bound alone, suppose only that $\lambda_i^{-1}\le C$
and $V$ is finite, without imposing a bound on $d_i$. Then
$\Prb(R_{i_1}>0)\gtrsim_C\min(1,z/\sqrt{1+V})$.
\end{prop}

\begin{proof}
For the upper bound take $D=\sqrt V$. We may suppose $z\le D$.
Stop at the first $S_i>D$ or at the end. A crossing has probability
at most $z/D$. The stopped second moment is at most $(D+C)z$.
On a path surviving without a crossing the sum in \eqref{eq:stop}
is at least $cV-C(1+D^\eta)$ by \eqref{eq:weight} and \eqref{eq:var}.
This is at least $cV/2$ for large $V$. The second identity in
\eqref{eq:stop} now bounds the remaining probability by $Cz/D$.

For the lower bound take $D=2\sqrt{1+V}$. From any value at least
$D$ the conditional probability of subsequent extinction is at most
$V/D^2\le1/4$. If $z<D$, stop at the first value at least $D$ or at
the end. The stopped variable has mean $z$, is at most $D+C$, and
is positive only on crossing or on survival without crossing. Hence
the final survival probability is at least $3z/(4(D+C))$.
\end{proof}

\begin{prop}[Transfer between times]\label{prop:transfer}
Suppose $f:E\to\ran$ has modulus $\md A$. For $0\le a<t$ with
$V=\Int2(A\mid a,t)$ greater than a fixed constant,
\begin{equation}
             p_{f(E)}(t)\le C V^{-1/2} p_E(a).            \label{eq:transfer}
\end{equation}
The proof needs only prefix assignments consistent with the floor
clock \eqref{eq:clock}. The constant is independent of the starting
time and the penalty there.
\end{prop}

\begin{proof}
Set $i_0=\ceil{a/Q}$ and $i_1=\floor{t/Q}$. We can assume
$i_0<i_1$. Group the occupied $i_0$ prefixes by their assigned target
prefix $y$ at $m_{i_0}$, and let the counts be $k_y$. Extend the
assignments to all descendants of those source prefixes. This can be
done successively, letting a missing child take an arbitrary extension
of its parent's label. By Lemma~\ref{lem:allocation} and
Proposition~\ref{prop:survival}, the fraction of descendants of $y$
covered at $m_{i_1}$ is at most $C k_y/(\lambda_{i_0}\sqrt V)$.
The use of $\lambda_{i_0}$ here is essential. Since
$m_{i_1}\le\floor{t/P}$,
\[
      p_{f(E)}(t)\le \frac{C}{\sqrt V}
              \sum_y b^{-m_{i_0}}\frac{k_y}{\lambda_{i_0}}
             =\frac{C}{\sqrt V}p_E(i_0Q).
\]
Use monotonicity for the final comparison.
\end{proof}

\begin{proof}[Proof of the one-way estimate in Theorem~\ref{th:size}]
Use \eqref{eq:transfer} with $a=0$ and $A=LW$ for the upper bound,
or the trivial bound when its energy is small. For the lower bound put
$I=\floor{t/Q}$ and $J=\floor{t/P}$. If $I=0$, even a constant
map covers a fraction $b^{-J}\ge1/q$. Otherwise use the ceiling
clock for $LW$ through $I-1$, and at $I$ take the larger of the
ceiling value and $J$. The last jump may be large, but the extra
contribution to $V$ is bounded since $b^J/q^I\le q$.
The initial value is one and the sum of the squared steps is at most
$C(1+V(t)/L^2)$. The lower bound of
Proposition~\ref{prop:survival} applies. Continue each source
$I$-cylinder constantly into its assigned target cylinder. The
ceiling clock gives modulus $L\md W$ even at the last split.
The fraction at $J$ is at least the fraction at the final assigned
level.
\end{proof}

Taking $t\to\infty$ in the upper bound gives the necessity of
$\Int2(A)<\infty$ for an image of positive measure. Conversely, if
this integral is finite, make one balanced allocation at all depths
of the ceiling clock. The consistent labels give a continuous map on
$\dom$. At every observation the lower bound is positive uniformly.
The image is compact, so has positive measure.

\subsection{The least and the most occupied paths}

The analogous complete-coverage computation uses a different power
of $\lambda$. We give it also on a late segment, where the initial
normalized supply can be very small.

\begin{lem}[Extreme allocations]\label{lem:extreme}
Suppose $\lambda_i\asymp U_i$ with $U_i$ nondecreasing,
and $d_i$ bounded as above.
\begin{enumerate}
\item If one starting target vertex has $R$ input copies and all
target descendants at the last observation are covered, then
\begin{equation}
                \sum_{i=i_0}^{i_1}\lambda_i^{-1}\le C R/\lambda_{i_0}.
                                                        \label{eq:all}
\end{equation}
If $R/\lambda_{i_0}>\sum_{i>i_0}\lambda_i^{-1}$, complete coverage
is possible.
\item For the floor clock of $A$ from the initial root, if the entire
source tree is assigned, some target prefix at $m_i$ receives source
mass at least
\begin{equation}
        c\big(1+\Int1(A\mid0,iQ)\big)b^{-m_i}.            \label{eq:peak}
\end{equation}
\end{enumerate}
\end{lem}

\begin{proof}
For the first assertion take the floor recurrence
$R_i=\floor{qR_{i-1}/d_i}$ from $R_{i_0}=R$. At each step some
child is no more occupied than the floor of the average. Conversely,
balanced allocation attains this guaranteed minimum. Thus the last
value is positive. Writing $z=R/\lambda_{i_0}$, we have
\[
     0<S_i\le z,\qquad
     \sum_{i>i_0}|e_i|/\lambda_i=z-S_{i_1}.
\]
Nonzero errors have size at least $1/d_*$. Apply \eqref{eq:weight}
with $s=1$, $D=z$, $L=U_{i_0}$. Since $zL\gtrsim1$,
the subtracted term is $O(z)$ even when $z<1$. This proves
\eqref{eq:all}. Sufficiency follows by bounding each error by one.

For \eqref{eq:peak} use the ceiling recurrence instead. Its value
is attained or exceeded by following a most occupied child. Now
$S_i$ is nondecreasing and at most $D=1+\sum_{j=1}^i\lambda_j^{-1}$.
The weighted bound gives
$S_i\ge cD-C(1+D^\eta)$. For bounded $D$ use $S_i\ge1$.
The mesh comparison proves the result.
\end{proof}

In particular the least number of root copies needed to cover the
entire target at a finite floor or ceiling clock through level $i$
is comparable to $1+\Int1(A\mid0,iQ)$. A surjection on the boundary
therefore requires $\Int1(A)<\infty$. Sufficiency for a single
copy and some multiplicative constant will follow from the
homeomorphism construction in Section~\ref{sec:exact}.

\section{Two estimates for large fluctuations}\label{sec:excursion}

We next quantify what happens off the typical scale in
\eqref{eq:survive}. The normalization can be very different on the
outward and return trips. In particular the error term in
\eqref{eq:weight} must retain its dependence on $L$.

\subsection{A quadratic payment on fixed blocks}

Call a segment an $(h,D)$-block if the individual balanced steps
have size at most $h$ and every balanced path which stays in
$(0,D]$ throughout it pays
\begin{equation}
                       \sum_i(S_i-S_{i-1})^2\ge8h^2 .
                                                        \label{eq:block}
\end{equation}
The payment uses the realized increments. By \eqref{eq:weight}
the same lower bound as for the sum of conditional variances, with
possibly different constants, holds for this sum on such paths.
Indeed if $e_i\ne0$ then $|e_i|\ge1/d_*$.

\begin{lem}[Moving the threshold]\label{lem:ramp}
On an $(h,D)$-block start at $z$ and denote the final value by $S$.
Use one of the following three choices of $X(u)$ and $g(u)$:
\[
\begin{array}{c|c|c}
X(u)&g(u)&\text{restriction}\\ \hline
 u-t&(u-t-h)_+&0\le t,\quad t+2h\le D\\
 t-u&(t-u-h)_+&2h\le t\le D\\
 2h-u&h\ind_{\{u=0\}}&2h\le D.
\end{array}
\]
Then
\begin{equation}
                 X(z)_+\le8\,\E g(S).                     \label{eq:move}
\end{equation}
\end{lem}

\begin{proof}
Write $x=X(u)$. If $x\le0$ there is nothing to prove starting
there. If $x\ge2h$, the conditional expected terminal payment from
$u$ is at least $x/2$, by convexity and preservation of the mean
in the first two rows, and absorption at zero in the third.

Start inside $0<x<2h$. Set $v=8h^2$ initially and subtract
$(S_i-S_{i-1})^2$ at step $i$. The quantity
\[
                         x^2+hx+v-8h^2
\]
has unchanged conditional mean at each step because $X$ has slope
$1$ or $-1$. Stop at the first exit of $x$ from $(0,2h)$ or the end.
At a lower exit $-h\le x\le0$ and the quantity is nonpositive.
With no exit, the state remained in $(0,D]$, so $v\le0$ and again
the quantity is nonpositive. At an upper exit $2h\le x\le3h$, it
is at most $4hx$, bounded by $8h$ times the conditional expected
terminal payment. The initial quantity was at least $hX(z)$.
Taking expectations proves \eqref{eq:move}.
\end{proof}

Consequently $j$ successive $(h,D)$-blocks, possibly followed by
an arbitrary tail, with $(j+1)h\le D$, give
\begin{equation}
          z\le8^j\E(S-Z)_+\qquad(0\le Z\le jh).           \label{eq:call}
\end{equation}
Apply the first row with $t=0,h,\ldots,(j-1)h$. On $m\ge1$
successive blocks with $(m+1)h\le D$, applying the second row
from $t=(m+1)h$ down to $3h$, then the third row, gives
\[
               ((m+1)h-z)_+\le 8^m h\,\Prb(S=0).
\]
In particular
\begin{equation}
           1-Zz\le8^m\Prb(S=0)
           \qquad\big(Z(m+1)h\ge1\big).                    \label{eq:put}
\end{equation}
The extra tail is allowed by convexity and absorption. The terminal
rewards in \eqref{eq:call} and \eqref{eq:put} are convex in the
terminal multiplicity. Hence both inequalities hold also for any
consistent assignment using all descendants, by
Lemma~\ref{lem:allocation}. There is no need to assume the actual
assignment is balanced or to choose new block endpoints on different
paths.

\subsection{Excursions in two normalizations}

\begin{lem}[Excursions]\label{lem:exc}
Let $n=2^k$ and $1/k\le w\le1$. Put $Z=\sqrt{n/w}$. In each part
consider a segment as in Proposition~\ref{prop:survival} with bounded
$d_i$ and with the comparisons of Lemma~\ref{lem:weighted}. Let $z$
be the starting normalized multiplicity, and $S$ the final one. Fix
$c_0>0$. For $k$ sufficiently large the estimates below hold uniformly.
\begin{enumerate}
\item If $L=1$ is admissible and $V\ge c_0n$, then
\begin{equation}
                 \E(S-Z)_+\ge c\exp(-C/w) z.              \label{eq:big}
\end{equation}
\item If $L=c_0n$ is admissible and $V\ge c_0 w^2/n$, then
\begin{equation}
          \Prb(S=0)\ge c\exp(-C/w)(1-Zz)_+.          \label{eq:dead}
\end{equation}
\end{enumerate}
Both lower bounds apply to any consistent allocation using all
descendants of the initial copies.
\end{lem}

\begin{proof}
We prove the estimates for the balanced rule. The last assertion
then follows from Lemma~\ref{lem:allocation}, since the two terminal
rewards are convex on the nonnegative integers. For a fixed small
$\delta>0$, take the following heights and step sizes:
\[
\begin{array}{c|c|c|c}
 & L&D& h\\ \hline
 \text{upward} &1&4Z&\delta\sqrt{nw}\\
 \text{downward}& c_0 n &4/Z & \delta w^{3/2}/\sqrt n .
\end{array}
\]
In either row the largest single increment in absolute value is
$O(1/L)=o(h)$. The fixed error in the lower bound \eqref{eq:weight}
with $s=2$ satisfies
\[
               O(L^{-2}+D^\eta L^{\eta-2})=o(h^2).
\]
For instance in the second row the second term is
$O(n^{-2+\eta/2}w^{\eta/2})$ and $h^2=\delta^2 w^3/n$.
All these little-oh estimates are uniform because $n=2^k$ and
$w\ge1/k$.

In the first row take $j=\ceil{Z/h}$ and in the second take
$m=\ceil{1/(Zh)}$. In each case $(j+1)h\le D$ or $(m+1)h\le D$
and the count is $O(1/(\delta w))$. Starting at the beginning of
the segment, make successive blocks by stopping each when the
deterministic sum of $\lambda_i^{-2}$ first reaches $K h^2$.
For a sufficiently large fixed $K$ they satisfy \eqref{eq:block}
by \eqref{eq:weight}. Each costs at most $(K+o(1))h^2$ of this
sum. The required total is at most $C K\delta n$ in the first row
or $C K\delta w^2/n$ in the second. Choose $\delta$ small after
$K$ so these are available, then take $k$ large. Apply
\eqref{eq:call} or \eqref{eq:put}, respectively.
\end{proof}

\section{The entire source forces a product bound}\label{sec:wholeNec}

We prove necessity in Theorem~\ref{th:entire}. Absorb $L_+$ into $A$
and $L_-$ into $B$. All constants in this section now depend only on
the bases. Put $H(t)=1+\Int1(A\mid0,t)$. We show
\begin{equation}
                     H(t)\Int1(B\mid t,N)\le C
                     \quad(0\le t\le N).                  \label{eq:hardy}
\end{equation}
It suffices to take $N$ finite, since an embedding of the entire
boundary gives embeddings on any finite level by choosing one
extension per word.

Take $4P\le t\le N$ and $i=\floor{t/(4Q)}$. By \eqref{eq:peak}
some target prefix $y$ at the forward floor clock $m_i$ receives a
set of source $i$-words of total mass at least $cH(t)\nu([y])$.
Indeed $H(iQ)\gtrsim H(t)$ by monotonicity of the integrand and
the bounded mesh error. Now use the \emph{reverse} clock
\[
       l_j=\max\{0,\floor{(jP-\ld B(jP))/Q}\},\qquad
       \lambda'_j=b^j/q^{l_j}.
\]
Let $j_0$ be the first $j$ with $jP\ge t/2$ and
$jP-\ld B(jP)\ge iQ$. Write $j_1=\floor{N/P}$.

If $j_0\le j_1$, all source words of length $l_{j_0}$ extending
those $i$-words must be reached from inside $[y]$. Here
$i\le l_{j_0}\le \floor{N/Q}$ and $m_i\le j_0$. A target word at
$j_0$ meeting the image determines just one source $l_{j_0}$-word.
The total available target mass is at most $\nu([y])$, so some
required word $x$ has normalized reverse supply
\[
    z=\frac{\#\{\text{assigned }j_0\text{-words for }x\}}
                    {\lambda'_{j_0}}\le C/H(t).
\]
Every descendant of $x$ at $l_{j_1}$ must be reached. By
\eqref{eq:all}, filling missing reverse branches if necessary,
\[
             \sum_{j=j_0}^{j_1} B(jP)^{-1}\lesssim z.
\]
The sum bound with right side $C/H(t)$ holds also for an empty
interval.

For $t\le u\le N$ put $j=\floor{u/P}$. If $j<j_0$, then
$jP\ge t/2$ so $B(u)^{-1}\le 2^{iQ+P-u}$. Its integral is
$O(1/H(t))$, since $H(t)\le 1+t$. For $j\ge j_0$ use the sum
bound. This proves \eqref{eq:hardy} for $t\ge4P$. The missing
initial time interval has bounded length and $H$ is bounded there.
This finishes necessity including the separate integral of $1/B$.

\section{Paying for both fluctuations on the same cylinders}
\label{sec:positive}

Suppose $f:E\to\ran$ satisfies \eqref{eq:bi} with $\mu(E)>0$. Write
$Y=f(E)$. Apply the one-way bound to the inverse to obtain
$\Int2(B)<\infty$. Suppose $\Int2(A)=\infty$. Put
\[
       n=2^k,\qquad
       P_k=\sqrt{2^k\Int2(B\mid t_k,t_{k+1})}.
\]
Here the times $t_k$ are defined by the original $A$, without its
multiplicative constant. In the clocks use $A'=L_+ A$ and $B'=L_- B$.
Constants in the necessity proof can depend on $L_\pm$ and $\mu(E)$.

\subsection{A preliminary lower bound on the reverse penalty}

We first show that for large $k$,
\begin{equation}
                            B(t_k)\gtrsim n .                 \label{eq:preB}
\end{equation}
Suppose $B(t_k)<n$. On the time interval $[t_k-n/4,t_k]$ use the
constant $M=B'(t_k)$ in the reverse floor clock. This is a relaxation
of the reverse constraints on the indicated levels. Here $t_k\ge n$
and $M\le L_- n$, so the clock needs no truncation at zero. Its
$\lambda'_j$ satisfy $M\le\lambda'_j\le qM$. Repeat the proof of
\eqref{eq:transfer} on this interval, using the normalization
$\lambda'_j/M$ in Proposition~\ref{prop:survival}. The sum of
inverse squares in the new units is comparable to $n$, and each
starting normalized supply is multiplied by $M$. Thus
\[
    \mu(E)\le p_E(t_k)
      \lesssim (M/\sqrt n)\,p_Y(t_k-n/4)\lesssim M/n .
\]
For the last inequality use $\fiA(t_k-n/4)\ge 3n/4$ and the
forward one-way bound. This proves \eqref{eq:preB}. Simply using
\eqref{eq:transfer} with the unscaled energy here would not suffice,
since that energy can be small.

\subsection{A large forward allocation}

Consider the large $k$ for which $P_k\ge1/k$. Write
\[
                 w=\min(1,P_k),\qquad Z=\sqrt{n/w}.
\]
Take source levels $i_0=\floor{t_{k-1}/Q}$ and $i_1=\floor{t_k/Q}$
and the forward floor clock for $A'$. Its sum of squared steps on
this interval is comparable to $n$. Extend every occupied source
$i_0$-word through the entire subtree down to $i_1$, assigning
consistent labels and keeping the original assignments wherever
the words meet $E$. Give every resulting $i_1$-word its ordinary
mass $q^{-i_1}$, whether it meets $E$ or not. For each target
$m_{i_1}$-word $y$, let $z_y$ be the total mass assigned to it
divided by $\nu([y])$. By \eqref{eq:big} in each starting group
and then summing with the target weights,
\begin{equation}
     \sum_y (z_y-Z)_+\nu([y])
         \ \ge\ c\exp(-C/w)p_E(t_{k-1}).              \label{eq:highmass}
\end{equation}
This estimate concerns the artificially completed tree. Even if
most of its high values use missing source words this will force a
loss in the assertion we want.

\subsection{A shortage in the reverse direction}

Use the reverse clock $l_j$ of Section~\ref{sec:wholeNec} for $B'$.
Take $j_0$ minimal with $j_0P\ge t_k$ and
$j_0P-\ld B'(j_0P)\ge i_1Q$, and put $j_1=\floor{t_{k+1}/P}$.
We claim
\begin{equation}
       j_1>j_0,\qquad \lambda'_j\gtrsim n\quad(j\ge j_0),\qquad
       \sum_{j_0<j\le j_1}(\lambda'_j)^{-2}\gtrsim w^2/n.
                                                            \label{eq:reverse}
\end{equation}
Indeed \eqref{eq:preB} and monotonicity give the middle bound.
Up to the first grid point after $t_k$ there is at most $P$ time to
pay at rate $O(n^{-2})$. For $u\ge t_k$ with $t_k\le jP\le u<(j+1)P$
and $j<j_0$, one has
\[
              B'(u)^{-1}\le \min(C/n,2^{t_k+P-u}).
\]
The square integrates to $O(n^{-2}\log n)$ in this range. Dropping
a further bounded number of grid cells has cost $O(n^{-2})$. The
original integral on $[t_k,t_{k+1}]$ for $B'$ was at least
$L_-^{-2}w^2/n$, which dominates these losses. The mesh comparison
now gives \eqref{eq:reverse}.

Fix a word $y$ in \eqref{eq:highmass}. Extend the
$i_1$-words assigned to it to \emph{all} their descendants at level
$l_{j_0}$. They have total mass $z_y\nu([y])$. Every such descendant
$x$ that meets $E$ can have its image only inside $[y]$. Assign
each $j_0$-word there meeting the image to its unique $l_{j_0}$-word.
If $R(x)$ reach $x$, then
\[
      \sum_x \mu([x])\,\frac{R(x)}{\lambda'_{j_0}}\le\nu([y]).
\]
Write $z'_x=R(x)/\lambda'_{j_0}$. By \eqref{eq:dead} and
\eqref{eq:reverse}, even completing all available inverse branches
cannot avoid missing at least a fraction
$c\exp(-C/w)(1-Zz'_x)_+$ of the descendants of $x$ at $l_{j_1}$.
Sum this using
\begin{equation}
 \sum_x\mu([x])(1-Zz'_x)_+
   \ \ge\ \left(\sum_x\mu([x])-Z\sum_x\mu([x])z'_x\right)_+
   \ \ge\ (z_y-Z)_+\nu([y]).                               \label{eq:joint}
\end{equation}
In particular a word introduced by completing the forward
assignments and missing $E$ causes no difficulty. The threshold
in the reverse estimate was chosen exactly to recover the forward
excess in \eqref{eq:joint}.

The descendant lists for different $y$ are disjoint. Since
$l_{j_1}Q\le t_{k+1}$, summing the losses and applying
\eqref{eq:highmass} gives, with adjusted constants,
\begin{equation}
       p_E(t_{k+1})\le
        \big(1-c\exp(-C/w)\big)p_E(t_{k-1}).               \label{eq:loss}
\end{equation}
The product along either parity stays positive, since
$p_E\ge\mu(E)$. The omitted $k$ with $P_k<1/k$ give a summable
series for any $C>0$. It follows that $\sum_k\exp(-C/P_k)<\infty$.

\subsection{A useful smoothing of the test}\label{sec:smooth}

If the last series converges for some $C$, set
\[
      R_k=2^{-k/4}+\sup_{\ell\ge0}2^{-|k-\ell|/4}P_\ell.
\]
Then $R_k\to0$, adjacent terms have ratio between $2^{-1/4}$
and $2^{1/4}$, and $\sum_k\exp(-C'/R_k)<\infty$ for some $C'$.
Indeed we can bound the exponential by the sum of the corresponding
exponentials for the two terms with $C'/2$ in place of $C'$, and
the one for the supremum by a sum over $\ell$. At fixed $\ell$
summing over the distance gives at most $C''\exp(-C/P_\ell)$
for sufficiently large $C'$, since the $P_\ell$ are bounded.
Finally,
\[
       P_k^2\le 2^k\tiB(t_k)=
               \sum_{j\ge0}2^{-j}P_{k+j}^2\le C''R_k^2 .
\]
This proves equivalence with \eqref{eq:second} and finishes
necessity in Theorem~\ref{th:pos}.

\section{Rotating partitions with protection at future levels}
\label{sec:grids}

The constructions will use no arithmetic assumptions. We first
describe the geometry and give all details on choosing the cuts.
In particular the endpoints fixed now must not create arbitrarily
short intervals at later steps.

\subsection{Mass intervals}

Represent the probability of either space by ordered mass intervals.
In a full tree, at integer level $h\ge0$ use the cylinders of
length $\ceil{h/Q}$ in lexicographic order, or the analogous cylinders
in the other base. Each cylinder receives an interval of its mass,
and its children partition that interval in order. A cut between
two intervals separates two different clopen sets, even at a common
real endpoint. We work with unions of whole consecutive cells of a
partition, so there is no identification of paths by real endpoints.

Here are the only grid properties needed, stated for a probability
on a compact space with distance variable $\tau$. The integer grids
are nested clopen partitions, rooted at level zero. At nominal
scale $0<v\le1$ take level $\ceil{\ld(1/v)}$. With fixed
$0<a\le 1\le H$, its elementary intervals have lengths in
$[av,Hv]$, its cells have $\tau$-diameter at most $Hv$, and
points in different cells have $\tau$-distance at least $av$.
All endpoints of coarser grids persist. In a tree take
$\tau=d_q$ or $d_b$.

The same hypotheses apply to compact, uniformly disconnected
$D$-regular probability spaces of diameter at most one, for
$\tau=d^D$, $D>0$. By regularity we mean mass comparable to
$r^D$ on balls of radius $0<r\le1$ centered in the space, and by
uniform disconnection that every chain of steps of length at most
$r$ has endpoints at distance at most $C r$. The equivalence classes
of such chains for $r=2^{-h/D}$ are the required clopen cells. They
contain the open $r$-balls of their points, have diameter at most
$Cr$, and are mutually separated by $r$. Order the children of each
cell arbitrarily. The two exponents used on the two spaces can be
different.

\subsection{Rescaling only the second length}

Fix a large integer $T=2^J$, set $r_i=T^{-i}$ and $u_i=(i-1)J$
for $i\ge1$. Choose a sequence $s_i$ with $s_1=1$, constant within
each of a succession of epochs. At a change we require
\begin{equation}
          0<a_0\le s_{i+1}/s_i\le a_1<1                   \label{eq:drop}
\end{equation}
for two fixed constants. A single infinite epoch is allowed. At
step $i$ divide all lengths on the second interval by $s_i$ for
the purposes of the construction. The ordinary grids $D_i$ have
actual nominal scales $r_i,s_i r_i$ respectively. The fine grids
$F_i$ have actual nominal scales
\begin{equation}
      \sigma_i^X=\eps r_i s_i/A(u_i),\qquad
      \sigma_i^Y=\eps r_i/B(u_i).
                                                        \label{eq:fine}
\end{equation}
Here $\eps>0$ will be small. Write
\begin{equation}
      c_i=s_i/A(u_i)+1/(s_i B(u_i)).
                                                        \label{eq:ci}
\end{equation}
We will always have $\sup_i c_i<\infty$ and require
$\eps\sup_i c_i$ sufficiently small. The fine grids are then
nested on each side and refine the corresponding ordinary grids.
In normalized length their scales are at most $\eps c_i r_i$.
Throughout a given epoch both ordinary grids have normalized
nominal scale $r_i$.

Put $\delta=T^{-2}$, choose $\eta>0$ small in terms of $a,H$,
and set $\kappa=\eta\delta/100$. The choice of $T$ can be made
after that of $\eta,a_0,a_1$. A cut $z$ introduced at step $i$
and kept as an endpoint is required to satisfy, in normalized lengths,
\begin{equation}
          |z-v|\ge\eta\delta r_j\quad
          (j>i,\ v\text{ an endpoint of }D_j,\ v\ne z).
                                                        \label{eq:future}
\end{equation}
On the first side this holds for all future $j$. On the second
it is required only until the end of the epoch. At an epoch change
we will replace \emph{both} ends of each retained second interval
and impose the condition using the new normalization. The initial
endpoints satisfy \eqref{eq:future} automatically.

\subsection{An avoidance argument}

Suppose a parent pair at step $i$ has normalized lengths $x,y$ in
$[\kappa r_{i-1},2H r_{i-1}]$, with $1/2\le y/x\le 3/2$.
Identify each interval periodically, mark its origin and all its
interior $D_i$ points, and identify the two circles by a rotation
in fractional length. The parameter runs over one circumference $x$
on the first side. A mark transported to the other side moves
with absolute speed between $1/2$ and $2$. Put $u=x/r_i$.
There are $O(1+u)$ marks. We can choose the rotation so that
every transported mark is at least $\delta r_i$ from the ends of
the receiving interval and at least $\delta r_j$ from the receiving
ordinary grid points for $j\ge i$ in the required range, up to any
prescribed finite level.

Here and below it suffices to impose finitely many conditions:
once the future grid is finer than the grid to which we round,
\eqref{eq:future} follows from nesting and the minimal mesh. To
prove the assertion choose an initial parameter interval of length
an integer multiple of $\delta r_i$ and at least $x/2$ inside a
full period. This is possible since
$x/(\delta r_i)\ge \eta T/100$. Round the bad parameter set at
stage $j$ outwards to a union of complete cells of length
$\delta r_j$, all partitions starting at the same left endpoint.
On an earlier cell $I$ or the full initial interval, the relative
length excluded at this stage is at most
\begin{equation}
               C(1+u)\delta\,(1+r_j/|I|).                 \label{eq:avoid}
\end{equation}
Indeed a transported point has at most one wrap during a full
period, and on $I$ it encounters $O(1+|I|/r_j)$ potential close
points. Each costs $O(\delta r_j)$ even after enlargement. The
endpoints of the parent are included at stage $i$.

On the full initial interval \eqref{eq:avoid} is $O(1/T)$, since
$\kappa T\le u\le 2HT$. On a cell from stage $j-3$ the length of
$I$ is $Tr_j$, so the same bound holds. Choose $T$ such that both
bounds are at most $1/8$. Conditional on surviving through $j-3$,
the loss is therefore at most $1/8$ since the conditioning set is
a union of such cells. At the first three stages use the whole
initial interval in place of this conditioning set. By induction
each of the at most two intervening stages has retained a fraction
at least $1/2$, so the conditional loss given survival until $j-1$
is at most $4/8$. This proves the assertion, choosing an interior
point of a surviving cell.

We use a second form of this argument. A bounded number of
points moving at speed one in normalized intervals can simultaneously
avoid all ordinary grids from $i+1$ onward, in the stated finite
range, by distances $\delta r_j$, provided the available parameter
interval has length at least $c\kappa r_i$ with $c>0$ fixed. Indeed
start with a subinterval of comparable length tiled by cells of
size $\delta r_{i+1}$. Formula \eqref{eq:avoid} with a fixed number
of points gives the two required small bounds, since
$\delta r_{i+1}/(\kappa r_i)=100/(\eta T)$.

\subsection{Rounding and control of the slope}

Cut both circles at the union of the two sets of marks. Since each
origin is marked, each pair of corresponding arcs consists of
ordinary intervals, with no wrap on either side. They can occur in
different orders. The cuts on each side include every internal
$D_i$ point, so the lengths are at most $Hr_i$. Marks of different
origin are separated by the choice of the rotation. Two marks
from the same side are separated on their original circle by the
grid mesh, \eqref{eq:future} for the old endpoints, or the entire
parent length if there is only one mark. The distortion in transporting
them is at most two. Each arc thus has length at least
$\eta\delta r_i/2$ on both sides.

Keep a side's own marks fixed. Round each incoming cut to a nearest
point of the corresponding fine grid. In normalized lengths each
motion is at most $H\eps c_i r_i$. By taking $\eps\sup_i c_i$
sufficiently small all intervals still have lengths at least
$20\kappa r_i$. Order is preserved, the parent endpoints still lie
on the fine grid by nesting, and each interval is contained in one
ordinary cell. For an incoming cut let $\sigma$ denote the normalized
fine scale. If $H\sigma\le\delta r_j/2$, the triangle inequality
gives \eqref{eq:future}. Otherwise, if $D_j$ is coarser, distinct
points of this grid and the fine grid are at distance at least
$a\sigma>a\delta r_j/(2H)$, and if finer, at least $ar_j$.
This justifies \eqref{eq:future} for $\eta$ sufficiently small.
It applies as well to the additional cuts below, which use the
second form of avoidance. A mark introduced by its own ordinary
grid has the protection automatically.

Denote by $x',y'$ the normalized child lengths and put $v=y/x$,
$v'=y'/x'$. We have, before any deletion or additional cut,
\begin{equation}
 \sum x'=x,\quad \sum y'=y,\quad
 |y'-v x'|\le C\eps c_i r_i,\quad
 |v'-v|\le C_T\eps c_i,\quad
 \sum(x'/x)v'=v .                                         \label{eq:slope}
\end{equation}
In particular, when following first-side mass the slope is a
martingale during each epoch, up to the first deletion.

\subsection{A change of normalization}

Choose $0<\xi<1/4$ so that $1-\xi>a_1$ in \eqref{eq:drop}.
Suppose $|v'-1|\le\xi$ at the end of an epoch. Leave the first
interval unchanged. In the \emph{new} normalization, the second
interval has length at least $(1-\xi)x'/a_1$. Inside it choose an
interval of normalized length $x'$, reserving a fixed positive
fraction of $x'$ at either end and still leaving an interval of
translations of length at least $c x'$. Both new ends can be made to
avoid the future grids in the new normalization from $i+1$ onward.
Round them in the current fine grid of the second side. Its mesh
in the new units is at most $H\eps c_i r_i/a_0$. Thus both cuts
remain strictly interior and satisfy \eqref{eq:future}. The new ratio
lies in $[1-\xi/2,1+\xi/2]$ if $\eps\sup_i c_i$ is sufficiently
small. The lengths in the new units belong to
$[\kappa r_i,2H r_i]$. This operation costs nothing on the first
side. The new ends are available for the next fine grid, since the
\emph{actual} scales in \eqref{eq:fine} decrease even across a change.

\subsection{The induced map}\label{sec:induced}

Each retained pair represents two clopen sets, each a union of
fine cells. After any additional cuts at this step they still lie
in the respective ordinary cells of step $i$. Thus nested surviving
pairs define a homeomorphism on the two compact limit sets, by the
vanishing diameters. A fine cell on one side at step $i$ can meet
only one retained piece there.

To check \eqref{eq:bi}, let $r>0$ be the first-side distance variable
of two surviving points. Take the last $i\ge1$ with $r<a\sigma_i^X$,
or take $i=0$ if there is no such step. For $i\ge1$ the points are
in the same fine cell, so $\rho\le Hs_i r_i$, and $\ld(1/r)\ge Ji$.
On the other hand
\[
        r\ge a\eps r_{i+1}s_{i+1}/A(Ji).
\]
Use $s_{i+1}/s_i\ge a_0$ and monotonicity of $A$. For $i=0$ the
same estimate uses $s_0=r_0=1$ and the diameter bound. With
$\rho<a\sigma_i^Y$ we similarly get $r\le Hr_i$ and use
$\rho\ge a\eps r_{i+1}/B(Ji)$. This proves both moduli with constants
$O_{T,a_0,H,a}(1/\eps)$. No condition on how the paired intervals
are ordered relative to one another is needed.

\section{Selecting the epochs for asymmetric moduli}
\label{sec:build}

\subsection{No deletion on the source}

Assume \eqref{eq:finitefirst}, and absorb the two constants into
$A,B$ as in Section~\ref{sec:wholeNec}. Then
\begin{equation}
   H_1(t)\Int1(B\mid t,N)\le2,\qquad
                     H_1(t)=1+\Int1(A\mid0,t).
                                                        \label{eq:prep}
\end{equation}
If $N<\infty$, extend both penalties beyond $N$ by their values
at $N$ times $2^{(t-N)/2}$. These are still penalties. We have
$H_1(N)/B(N)\lesssim1$, trivially for $N\le2$ and otherwise
by applying \eqref{eq:prep} at $N/2$ and using
$H_1(N)\le2H_1(N/2)$. Thus \eqref{eq:prep} holds on the extended
interval up to a universal constant. We use this extension in
the grid construction below, retaining the original penalties
for the final comparisons on the finite source.

Use the grids of Section~\ref{sec:grids}. Put
\[
          h(t)=1+\frac{\Int1(A\mid0,t)}{2J},
          \qquad s_i=2^{-\floor{\ld h(u_i)}} .
\]
The increment of $h$ per step is at most $1/2$, so changes are by a
factor $1/2$. On any epoch of constant value $s$,
\begin{equation}
                \sum_{i\text{ in the epoch}} c_i\le C_J .    \label{eq:epoch1}
\end{equation}
In fact the integral of $1/A$ during the epoch is $O(J/s)$.
The tail integral of $1/B$ at its start is $O(s)$ by
\eqref{eq:prep}. To pass to left endpoint samples, the first term
for $1/A$ is at most one, and $1/B(u)\le 2\Int1(B\mid u,u+1)$
by the penalty assumption. All constants are independent of the
two original penalties and multiplicative constants.

Begin with slope one. By \eqref{eq:slope} and \eqref{eq:epoch1},
for one fixed sufficiently small $\eps$ the total change along
every path in each epoch is less than $\xi/2$. Make the change
of normalization at each drop as above. No first-side points are
lost. The limit map and Section~\ref{sec:induced} prove sufficiency
on the infinite source, including the uniform constants. For the
infinite qualitative version one simply chooses $L_\pm$ large enough
to satisfy \eqref{eq:finitefirst}.

For finite $N$ the tree grids allow $H=1$. Take one path per
word of length $\floor{N/Q}$. Distinct words have $r>2^{-N}$,
so the forward estimate uses the original $A$. For the inverse
estimate let $i$ be the last step with $\rho<a\sigma_i^Y$, or
zero if there is none, as in Section~\ref{sec:induced}.
Then $r\le r_i=2^{-Ji}$ even at $i=0$, so $Ji<N$.
Writing $\widetilde B$ for the extension, we obtain
\[
 \rho\ge\frac{a\eps r_{i+1}}{\widetilde B(Ji)}
       =\frac{a\eps r_i}{T B(Ji)},\qquad \ld(1/\rho)\ge Ji .
\]
Monotonicity of the original $B$ therefore gives
$r\le T\rho B(\ld(1/\rho))/(a\eps)$, even if $\rho<2^{-N}$.

\subsection{Deletion allowed on the source}

Assume the hypotheses of Theorem~\ref{th:pos}. When $\Int2(A)$ is
finite use the construction of Section~\ref{sec:exact} below, so assume
that it is infinite. Use the smoothed $R_k$ of Section~\ref{sec:smooth}.
For all sufficiently large $k$, the interval $[t_k,t_{k+1})$ contains
at least one of the $u_i$, since $t_{k+1}-t_k\ge2^k$. In that interval
use
\[
                s_i=c_*\sqrt{R_k/2^k}\qquad(u_i\in[t_k,t_{k+1})).
\]
Choose $c_*$ such that the first of these values is one, and put
$s_i=1$ for all preceding steps. The ratios at changes lie in
$[2^{-5/8},2^{-3/8}]$. Write $I_k=\{i:u_i\in[t_k,t_{k+1})\}$.
We claim
\begin{equation}
                   \sum_{i\in I_k} c_i^2\le C R_k.          \label{eq:epoch2}
\end{equation}
The constant here can depend on the penalties. Indeed the sum of
$A(u_i)^{-2}$ is $O(1+2^k)$ on this interval. For the other sum
use
\[
  \sum_{i\in I_k} B(u_i)^{-2}
    \le B(t_k)^{-2}+\frac{P_k^2}{J2^k},\qquad
  B(t_k)^{-2}\le\frac{P_{k-1}^2}{2^{2(k-1)}}.
\]
The second inequality uses the preceding interval. As $P_k\le R_k$
and $R_{k-1}\asymp R_k$, this proves \eqref{eq:epoch2}.
In particular $\sup c_i<\infty$.

In each epoch delete pairs at the first exit of their slope from
$[1-\xi,1+\xi]$. On every surviving parent at the start of the
epoch we have $|v-1|\le\xi/2$. For the first finite part up to
the end of the first $I_k$ take $\eps$ sufficiently small that
there are no deletions. In a later epoch, condition on any starting
pair and follow relative first-side length. After an exit freeze
the slope. By \eqref{eq:slope} its stopped increments have mean
zero conditionally and absolute bounds $C_T\eps c_i$. Thus the
conditional fraction of first-side length discarded in this epoch
is at most
\begin{equation}
                     2\exp(-c/(\eps^2 R_k)).
                                                        \label{eq:chernoff}
\end{equation}
Indeed, for a mean-zero increment bounded in magnitude by $d$ its
exponential moment with parameter $\alpha$ is at most
$\cosh(\alpha d)\le\exp(\alpha^2 d^2/2)$ by convexity. Iterate,
use \eqref{eq:epoch2} and optimize for a displacement of at least
$\xi/2$ in either direction at the end of the stopped epoch.

The sum of \eqref{eq:chernoff} tends to zero as $\eps\to0$, by
Section~\ref{sec:smooth}. Use the change of normalization for
every surviving pair. Only second-side length is lost in that
operation. The limit therefore retains any required fraction
less than one of first-side mass and satisfies \eqref{eq:bi}.
This proves Theorem~\ref{th:pos}.

\section{Exact preservation on compact sets}\label{sec:exact}

For Theorem~\ref{th:onto} it remains to construct the two
homeomorphisms. Necessity follows by applying the one-way bounds in
both directions. Write $W=\min(A,B)$, which is a penalty. The
finiteness of both integrals of order $j$ is equivalent to
$\Int j(W)<\infty$. Use Section~\ref{sec:grids} with both penalties
$W$ and $s_i=1$ throughout. Write $b_i=W(u_i)^{-2}$.

If $\Int1(W)<\infty$, we can choose $\eps$ so that
$C_T\eps\sum_i\sqrt{b_i}$ is arbitrarily small. Then
\eqref{eq:slope} keeps every slope arbitrarily close to one,
without deleting anything. This gives the homeomorphism of the
whole spaces. Taking both penalties equal to the desired one gives
also the surjection in Theorem~\ref{th:onto}.

Suppose now that $B_*=\sum_i b_i<\infty$. We want exact agreement
of the restricted measures. A bounded density ratio alone would be
insufficient. For a collection of surviving intervals let
\[
                         H_*=\sum x(v-1)^2.
\]
The sum is over pairs with lengths $x,y$ and slope $v=y/x$.
In an ordinary rotation step, before deletion we have on each
parent
\begin{equation}
 \sum x'(v'-1)^2
          = x(v-1)^2+\sum \frac{(y'-v x')^2}{x'} .
                                                        \label{eq:square}
\end{equation}
By \eqref{eq:slope} the total increase in $H_*$ is at most
$C_T\eps^2 b_i$. Delete pairs with $|v'-1|>1/2$. The sum of
the losses on both sides is at most a fixed constant times the
energy removed since $1+v'\le C(v'-1)^2$ on these pairs.

At certain steps do the following additional operation on each
surviving pair. Write $z$ for the shorter length, $z+d$ for the
longer. Split the shorter interval at distance $w$ from its start,
and remove the segment between $w$ and $w+d$ from the longer one,
measuring from its own start. Before rounding, the remaining two
pairs have exactly equal lengths. Choose $w\in[z/3,2z/3]$ with
all three cuts protected from future grids as in
Section~\ref{sec:grids}. This is possible because $z\ge20\kappa r_i$.
Round the three cuts in the respective current fine grids, using
one monotone rule on the longer side. The removed length after
rounding can be zero. The two pairs have lengths at least
$\kappa r_i$ on each side, have protected endpoints, and satisfy
\[
                  |v_{\rm new}-1|\le C_T\eps\sqrt{b_i}.
\]
The freedom to translate the \emph{middle} deletion is used even
when $d$ is extremely small. Moving an old endpoint through a distance
$d$ need not offer enough choices.

After this reset $H_*\le C_T\eps^2 b_i$. The sum of the additional
discarded lengths is at most
\begin{equation}
        \sum d+C_T\eps\sqrt{b_i}
              \le\sqrt{H_{*,{\rm before}}}+C_T\eps\sqrt{b_i}.
                                                        \label{eq:trim}
\end{equation}
Indeed $\sum x\le1$, and before the reset the number of pairs is at
most $1/(20\kappa r_i)$. Choose $0=N_0<N_1<N_2<\cdots$ with
$\sum_{i\ge N_j} b_i\le4^{-j}B_*$ for $j\ge1$. Reset at $N_j$.
On $N_{j-1}<i\le N_j$ the initial energy plus all increases from
\eqref{eq:square} is at most $C_T\eps^2 4^{-(j-1)} B_*$.
Summing first the ordinary losses and then those in \eqref{eq:trim}
gives total loss at most
\[
                 C_T(\eps^2 B_*+\eps\sqrt{B_*})
\]
on the two sides together.

For each fixed retained pair, the masses of its surviving descendants
on the two sides at the reset levels have difference tending to
zero by the uniform slope estimate following the reset. Taking
limits gives equality on each such pair intersected with the
surviving sets. These partitions generate the Borel sets, so the
homeomorphism takes one restricted measure to the other. To retain
exactly a prescribed mass $m<1$, first make the limiting mass larger
than $m$. Then truncate the first surviving compact set by a closed
initial subinterval in the original mass coordinate. This coordinate
is continuous, as is seen by nested intervals of vanishing mesh,
and its pushforward of the original probability is Lebesgue measure.
In particular its restriction has no atoms, and a cutoff of mass
$m$ exists. Take the corresponding compact image. This completes
the proof of Theorem~\ref{th:onto}.

\section{Common choices and finite two-way costs}\label{sec:many}

One feature of the construction will be useful when several
comparisons must use the same set of labels. Separate pairwise
matchings would not give this.

\begin{prop}[One choice for several spaces]\label{prop:joint}
Fix $l\ge2$ spaces with the grid properties of
Section~\ref{sec:grids}. For $\Int2(W)<\infty$ one can choose a
single probability space of labels with continuous injective maps
to compact subsets of each space of prescribed common mass $0<m<1$.
The marginals are the normalized restrictions, and every ordered
pair of coordinates satisfies the modulus $C\md W$ in the distance
variables of the spaces. For $\Int1(W)<\infty$ one can use the entire
spaces, without prescribing the marginals.

In $l$ full trees of bases $q_j$, put $Q_j=\ld q_j$. Fix $B_0,C_0$.
For $d\ge0$, take word lengths $n_j\ge0$ with $|n_j Q_j-d|\le C_0$.
If $\Int2(W\mid0,d)\le B_0$, there exist $M\ge c2^d$ tuples of words,
distinct in every coordinate, such that the above ordered pair
bounds hold between tuples with a uniform constant. Under the uniform
law on the tuples, the marginal mass of a prefix of $u$ bits is
at most $C2^{-u}$. Here $u$ is the digit length times $Q_j$. The
constants depend only on $B_0,C_0$ and the list of bases.
\end{prop}

\begin{proof}
Use a reference interval of length $x$ on side one and keep the
ratios of lengths to $x$ between $1/2$ and $3/2$. On circles of
fractional length one rotate side $j$ by $(j-1)t/x$, with
$0\le t\le x$. A mark from one side, seen on any other, travels
at speed bounded above and bounded away from zero, with at most
$l$ wraps. Hence \eqref{eq:avoid} holds with a constant depending
on $l$. Take $T$ sufficiently large for this constant. Cut at
the union of \emph{all} marks, preserving own marks, and then
round. The minimal arc estimates hold up to fixed factors, since
any two marks can first be compared in the coordinates of one
of their original sides. If necessary decrease $\eta$ at the outset.
Formula \eqref{eq:slope} holds for each ratio to the reference
length with $c_i=2/W(u_i)$.

For the large compact subsets, add the $l-1$ energies relative to
the first side. Delete as soon as one ratio fails the test. Immediately
after one ordinary step all ratios are bounded by two, so the
loss on all sides is bounded by a constant times the energy
removed. For the middle cuts take the shortest length $z$ and
the lengths $z+d_j$ on all other sides. Use $w,w+d_j$ on each
of them, with a \emph{common} $w\in[z/3,2z/3]$. The bounded-number
version of avoidance applies to all these cuts. The sum of the
$d_j$ over all sides and pairs is bounded by $C_l\sqrt{H_*}$,
since within each pair every excess is at most twice the largest
deviation from the reference length. The reset and limit argument
of Section~\ref{sec:exact} proves the first assertion, with the
first compact subset as label space. The whole-space construction
requires only summing absolute slope changes.

For the finite assertion use the same ordinary steps, with the same
deletion rule, without any reset. Stop at the largest $i$ with
$Ji\le d-C_1$ for a sufficiently large fixed $C_1$. For short
intervals $d<C_1+J$ one tuple suffices after decreasing $c$.
The sum of $W(u_j)^{-2}$ through step $i$ is at most
$1+B_0/J$. A fixed sufficiently small $\eps$ thus preserves at least
half the first-side length. Each retained interval on each side has
length between $\kappa 2^{-Ji}$ and $H2^{-Ji}$. Choose $C_1$ such
that it contains an entire terminal cylinder of the indicated length,
and select one such cylinder on each side of each tuple of intervals.
This argument works even if the last fine grids are much finer
than the terminal cylinders. There are at least $c2^d$ tuples.
The distance bound follows by the last-common-fine-cell argument
of Section~\ref{sec:grids}, taking an arbitrary point from each
selected cylinder. Indeed different tuples are already in different
pieces at step $i$, so this last step cannot be a common fine cell
for two of their points. Finally a prefix of $u$ bits has at most
$2^{d+C_0-u}$ distinct terminal extensions. Divide by $M$.
\end{proof}

The same ordinary construction on an infinite interval with
$\Int2(W)\le B_0$ gives a common probability with marginal prefix
masses at most $C2^{-u}$, with constants depending only on the bases
and $B_0$. This follows either by the first assertion with $m=1/2$
and the uniform loss bounds in Section~\ref{sec:exact}, or by keeping
the first-side probability on the ordinary surviving tree. In the
latter case each retained piece on any side has length comparable
to that of its partner on the first side. To bound a cylinder, sum
over pieces inside it at a level where the ordinary grid refines it.

\subsection{Iteration of the two one-way upper bounds}

Use \eqref{eq:transfer} with penalty $LW$ in both directions.
Whenever $V(t)-V(a)=B_1 L^2$ for a sufficiently large fixed
$B_1$, we have
\[
  \max(p_E(t),p_{f(E)}(t))\le
            \tfrac12\max(p_E(a),p_{f(E)}(a)).
\]
Iteration and monotonicity on the remainder give \eqref{eq:decay}.
For a finite matching extend each word by any single infinite tail,
which does not change the distances between distinct words.
The same estimate bounds the number of pairs as asserted.

\subsection{Concatenation at bounded energy}

Choose $L_0$ sufficiently large in terms of the two bases, and
suppose $L\ge L_0$. Put $W_*=(L/L_0)W$. Split the time interval
into successive blocks with $\Int2(W_*)=1$ on each, with a last
finite or infinite remainder of energy at most one if necessary.
For finite terminal time use exactly that endpoint. For infinite
time if the remaining energy equals one, use a single infinite
block. On a finite block $[a,a+d]$ use the word lengths
\[
       n_j=\floor{(a+d)/Q_j}-\floor{a/Q_j},
\]
and the penalty $u\mapsto W_*(a+u)$. Apply
Proposition~\ref{prop:joint} with $B_0=1$ and $C_0=\max Q_j$.
On an infinite remainder use its infinite version. Concatenate
the selected tuples independently across blocks, taking the
common probability just described on each. The label space is compact
and its coordinate maps are continuous and injective.

To compare distances take the first block in which two labels differ.
With $u$ common bits inside the block in the first coordinate the
actual distance there is $2^{-u-Q_1\floor{a/Q_1}}$.
The corresponding distance in the second coordinate is at most
$C 2^{-a-u} W_*(a+u)$. The actual first-coordinate prefix time
differs from $a+u$ by at most $Q_1$, and $\ld W_*$ is $1$-Lipschitz.
Thus the desired constant is achieved by choosing $L_0$ large.
Reverse the coordinates for the other direction. At a time $t$
one pays at most one fixed factor per block through that time in
the prefix mass bound. The number of such factors is at most
$1+L_0^2 V(t)/L^2$. This proves \eqref{eq:mass}. The same calculation
at a finite endpoint gives the lower bound on the number of tuples.
It completes Theorem~\ref{th:size}.

\begin{proof}[Proof of Corollary~\ref{cor:dim}]
Put $W=1$. The marginal estimate \eqref{eq:mass} gives the
Hausdorff dimension lower bound by the mass distribution principle.
For an upper bound on the Assouad dimension, restrict any candidate
pair to a source cylinder at depth $\floor{a/Q}$. Its source
occupancy at $a$ is at most $q2^{-a}$. Its image lies in one
cylinder of mass at most $bqL2^{-a}$ by the forward clock. Iterating
the upper bound starting at $a$ gives at most
$C_L 2^{t-a}\exp(-c(t-a)/L^2)$ occupied source cylinders at
$\floor{t/Q}$ there. Balls are cylinders up to the fixed mesh
change. This proves the required local covering bound and hence
also the Hausdorff dimension upper bound.

Finally suppose the two Lipschitz constants are $U,V$ with $UV\le D$,
allowing one constant to be less than one. For a nonsingleton set
both are positive. Prepend fixed prefixes of lengths $i,j$ on the
two sides. The constants become $q^i b^{-j}U$ and $b^j q^{-i}V$.
Choose a nonnegative $i$ or $j$, taking the other zero, to
approximate $\sqrt{V/U}$ by $q^i b^{-j}$ to within a fixed
factor. Both new constants are $O(\sqrt D)$, and neither dimension
has changed. The converse uses $L=\sqrt D$.
\end{proof}

\section{Geometric examples and whole-space measure constraints}
\label{sec:examples}

The constructive implications of Theorems~\ref{th:entire},
\ref{th:pos} and \ref{th:onto} hold under the grid hypotheses of
Section~\ref{sec:grids}, using the indicated distance variables.
Their necessity on two independent trees is a uniform obstruction
to weakening these tests in this class.

For two strongly separated systems of $q$ and $b$ similarities, each
system homogeneous, write their respective dimensions as $D_X,D_Y>0$.
The coding maps compare $d_q,d_b$ to the Euclidean distances to
the powers $D_X,D_Y$, up to fixed factors. Indeed, if $a$ is the
common contraction of the first system, then $a^{D_X}=1/q$,
and distances between points first differing after $i$ digits are
between the first-level separation times $a^i$ and the diameter
times $a^i$. The same computation holds on the other side. Thus,
after normalizing diameters to one, all the qualitative tests apply
to these distance variables with the uniform self-similar measures.
For instance, for equal dimension $D$ the deficit from $D$ for
the best Euclidean Hausdorff dimension with Lipschitz constants
at most $L$ in both directions has order $L^{-2D}$, since the
constants in mass coordinates have order $L^D$ and dimensions
are multiplied by $D$ on returning to Euclidean distance.

If $q,b$ are multiplicatively dependent, splitting letters into
blocks over a common base gives a measure-preserving bi-Lipschitz
homeomorphism on the entire boundaries. At the other extreme,
when the prime supports of the bases differ, preservation of the
full probabilities is impossible for any homeomorphism.
The qualitative criterion below is a special case of the
classification by clopen values in Akin, Dougherty, Mauldin and
Yingst \cite[Theorem 2.3(d) and Lemma 5.2(b)]{ADMY}. Indeed,
uniform Bernoulli measures are good, as one sees by refining
both clopen sets to one depth. Their clopen values are precisely
$\{k/q^m:m\in\mathbb Z_{\ge0},\ 0\le k\le q^m,\ k\in\mathbb Z\}$ for base $q$.
We include the argument to obtain both optimal exponents with a
single map.

\begin{prop}[Full probabilities]\label{prop:primes}
A homeomorphism taking $\mu_q$ to $\mu_b$ exists exactly when $q$
and $b$ have the same prime divisors. In this case the largest
forward H\"older exponent among such homeomorphisms is
\[
          \frac{P}{Q}\min_{p\mid b}\frac{v_p(q)}{v_p(b)} .
\]
This exponent and the corresponding reverse optimum are attained
by the same homeomorphism.
\end{prop}

\begin{proof}
A clopen set is a finite union of equal-depth cylinders. Hence
the preimage of a first-level $b$-cylinder requires $b\mid q^n$
for some $n$. Apply this in both directions. If the map is
$\alpha$-H\"older, the first $n$ digits determine at least
$m=\floor{\alpha nQ/P-O(1)}$ output digits for large $n$.
Uniformity gives $b^m\mid q^n$, proving the exponent bound.
Conversely identify a $q$-letter with $v_p(q)$ independent
$p$-digits for each $p\mid q$. Keep each prime's stream in its
original order and regroup into packets of $v_p(b)$ digits per
output letter. This gives a homeomorphism preserving the full
probabilities and reading $\min_{p\mid b}\floor{nv_p(q)/v_p(b)}$
output letters from $n$ input letters. The inverse regroups the
same streams.
\end{proof}

\section{Verification boundaries}

The companion Lean files use rational arithmetic for finite trees.
The \texttt{CantorModuli} library contains the arithmetic record
and separation argument on bounded intervals, a composition of
certified scale bands, optimal integer allocation and the survival
bounds with explicit step and payment hypotheses. Numerical
certificates must be supplied. In particular the logarithmic-form
theorem and the full derivation of uniform asymptotic constants in
Section~\ref{sec:round} are mathematical inputs to the paper proof.

The entry point \texttt{PairedClocks} verifies the quadratic identity,
its threshold comparison, iteration over certified blocks and
combination on the same families of descendants. More precisely,
\texttt{Coupled.loss} gives the loss factor $8^{-(j+m)}$ when $j$
forward blocks and $m\ge1$ reverse blocks of step bounds $h,h'$
satisfy $jh(m+1)h'\ge1$ and the corresponding height conditions.
The formal objects are finite allocations with conserved counts,
reverse supply constraints and clock certificates. The reduction
from a metric embedding, the choice of block scales and the series
criterion are in the paper. For the converse constructions, the
finite avoidance, energy and trimming inequalities have separate
algebraic proofs in \texttt{CantorModuli}. The construction of the
grids, concentration, limiting measures and dimension conclusions
are not formalized here.

\begingroup
\small
\par\medskip\noindent{\small\href{https://github.com/AxelHu/lean-formalizations/tree/046a300015f81fab80bb1286d989c0f4fc5ae1d5/cantor-moduli}{Lean proofs and reproduction guide}\quad\textperiodcentered\quad\href{https://github.com/AxelHu/lean-formalizations/blob/046a300015f81fab80bb1286d989c0f4fc5ae1d5/cantor-moduli/Lean/PairedClocksStatement.lean}{Formal statements}}\par

\endgroup
\end{document}